\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,67,89}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Zhonghan Wang},pdftitle={The knot 12n846 has infinite topological concordance order},
pdfsubject={A computer-assisted proof with a finite certificate and a conditional Lean 4 formalization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Knot}{12n_{846}}

\newcommand{\tD}{\widetilde D}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arxref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1.5em}\bfseries The knot \(\Knot\) has infinite topological\\[2pt] concordance order}
\author{Zhonghan Wang\\[-1pt]\small Independent Researcher\\[-1pt]\small\href{https://orcid.org/0009-0005-0318-3804}{ORCID 0009-0005-0318-3804}}
\date{\small 14 December 2026 \quad$\cdot$\quad Preprint 1.0.0 \quad$\cdot$\quad Not peer reviewed}
\ifdefined\XeTeXgenerateactualtext\XeTeXgenerateactualtext=1\fi
\begin{document}
\maketitle
\begin{abstract}
We show that no positive multiple of \(\Knot\) is topologically slice.
The five-fold cyclic branched cover has first homology
\((\Z/701)^2\). To apply the Kirk--Livingston obstruction we evaluate
Fox determinants at two points of a quadratic finite field.
For a character on either eigenaxis, an odd number of zero
coordinates gives odd multiplicity at the first point. If neither
axis gives this obstruction, the linking form forces a mixed
character supported on two coordinates with a simple zero at the
second point. Two simple-root checks and 2,101
nonvanishing checks suffice for all positive multiples.
We give an exact certificate and a Lean~4 formalization conditional
on geometric data and topological inputs.
\end{abstract}

\section{The remaining case}
Collins identified the prime 701 in the five-fold cover as a computational
obstacle for \(\Knot\) \cite[Ch.~8]{Col}. In their study of the smooth
concordance order of the Conway knot, Donatone, Kegel, Lewark and Tru\"ol
\cite[\S 4, p.~12]{DKLT} list \(\Knot\) as the only twelve-crossing knot
of undetermined concordance order. They report that it is BPH-slice,
which takes it outside the scope of their satellite test.

\begin{theorem}\label{main}
Let \(K=\Knot\) in the Hoste--Thistlethwaite table, with either orientation.
For every integer \(n>0\), the connected sum \(K^{\# n}\) does not bound
a properly embedded, locally flat disk in the standard four-ball.
Consequently \(K\) has infinite order in both the topological and the
smooth knot concordance groups.
\end{theorem}

The proof uses the two eigenspaces and the pairing idea of
Collins \cite[\S 5.5]{Col}. We give the linear algebra needed here,
including the sign of the second character in a pair.
The computational step tests local multiplicities at two fixed points
of conjugate inversion. This permits a calculation with \(55\)-by-\(55\)
matrices over a field of size \(2803^2\), without factoring polynomials
over a cyclotomic field of degree 700.

\section{The slice obstruction}
Put \(q=701\), let \(\zeta\) be a primitive \(q\)-th root of unity,
and write \(E=\Q(\zeta)\) and \(\Lambda=E[t,t^{-1}]\). The involution
\(h\mapsto h^*\) conjugates coefficients and replaces \(t\) by \(t^{-1}\).
For an oriented knot \(J\), let \(X_5(J)\) be the five-fold cyclic cover
of its exterior, let \(\Sigma_5(J)\) be its cyclic branched cover of
the same degree, and put \(H(J)=H_1(\Sigma_5(J),\Z)\).
The meridional exponent \(\epsilon\) on the exterior group gives
\(\epsilon_5=\epsilon/5\) on the subgroup of the cover.
Pull a character \(\chi:H(J)\to\F_q\) back by filling and abelianization.
We use the right action
\[
 f\cdot\gamma=f\,\zeta^{\chi(\gamma)}t^{\epsilon_5(\gamma)}
 \qquad(\gamma\in\pi_1 X_5(J)).
\]
Denote the order of \(H_1(X_5(J),\Lambda_\chi)\) by
\(\Delta_{J,\chi}\), up to a unit of \(\Lambda\). We take order zero
if there is a free summand.

We use the obstruction of Kirk and Livingston \cite[Thm.~6.2]{KL}
in the formulation of Herald, Kirk and Livingston
\cite[Thm.~8.1]{HKL}. For the locally flat topological category
see Miller \cite[Thm.~2.1]{Mil}. The primes \(5,q\) are distinct
and odd. If \(J\) is topologically slice, there is a deck-invariant
subgroup \(M\subset H(J)\) with \(M=M^\perp\) for the linking form,
such that \emph{every} character killing this same \(M\) with nonzero
order satisfies
\begin{equation}\label{norm}
 \Delta_{J,\chi}=c\,t^k(t-1)^e h h^*,\qquad
 c\in E^\times,\quad k\in\Z,\quad h\in\Lambda .
\end{equation}
Here \(e=1\) for a nontrivial character and \(e=0\) for the trivial
one. We only use the assertion when the order is nonzero.
We will exhibit a violating character for every possible \(M\).

\section{A marked presentation and its characters}
\subsection{Diagram and cyclic kernel}
Use the following oriented PD code from KnotInfo \cite{KI}, in row order.
\[
\begin{array}{rrrr}
(1,7,2,6)&(12,4,13,3)&(14,5,15,6)&(7,16,8,17)\\
(22,10,23,9)&(20,12,21,11)&(18,13,19,14)&(15,24,16,1)\\
(2,17,3,18)&(4,20,5,19)&(10,22,11,21)&(8,24,9,23)
\end{array}
\]
As a check, turning the diagram over reverses the cyclic order and
interchanges over and under. The resulting signed DT code and
flip bits are \texttt{lalcFGhKJIlABED.010111011000}, as in
the SnapPy census entry \texttt{K12n846} \cite{Snap}.

Number the Wirtinger arcs \(0,\ldots,11\) by increasing label of their
terminal incoming underpass. Each edge belongs to the arc ending at
the first such label at or after it, cyclically. For a PD quadruple
\((a,b,c,d)\), take \(W\) to be the arc containing \(b\).
If \(d=b+1\) cyclically, take \(X,Y\) to be the arcs containing
\(a,c\), respectively. Otherwise interchange \(X,Y\).
Use meridians \(g_i\) with Wirtinger relation \(g_Wg_X=g_Yg_W\)
and put \(m=g_{11}\). This fixes a choice of meridional direction.
Changing all generators to their inverses interchanges the two
conjugation conventions. Choose the orientation so that \(\epsilon(m)=1\).
Reversing the orientation of a disk reverses its boundary, so the
conclusion will be independent of this choice. The triples are
\[
\begin{array}{rrrr}
(3,1,0)&(2,7,6)&(3,7,8)&(9,3,4)\\
(5,0,11)&(6,11,10)&(7,9,10)&(0,8,9)\\
(9,1,2)&(10,3,2)&(11,6,5)&(0,5,4).
\end{array}
\]
Omit the final, redundant Wirtinger relation. For this particular
list \texttt{Paper.last\_rel} also verifies the implication from the
first eleven in an arbitrary group.

Use the coset representatives \(1,m,\ldots,m^4\). Write
\[
 z=m^5,\qquad s_{j,i}=m^j g_i m^{-j-1},\qquad
 s_{j,11}=1,\qquad s_{j+5,i}=z s_{j,i}z^{-1}.
\]
Reidemeister--Schreier rewriting gives \(z\) and the \(55\) generators
\(s_{j,i}\), \(0\le j<5\), \(0\le i<11\). The usual last-sheet
generator is \(s_{4,i}z\), an invertible change of generators with
\(z\) retained. Rewriting each retained relation at each sheet gives
\begin{equation}\label{rel}
 s_{j,W}s_{j+1,X}s_{j+1,W}^{-1}s_{j,Y}^{-1}=1 .
\end{equation}

\subsection{The branched cover}
Filling kills \(z\). Abelianizing \eqref{rel} now gives rows
\(\mathbf e_{j,W}+\mathbf e_{j+1,X}-\mathbf e_{j+1,W}-\mathbf e_{j,Y}\),
where sheet indices are cyclic and \(\mathbf e_{j,11}=0\).
Order rows by sheet then crossing, and columns by sheet then arc.
The determinant is \(-491401=-q^2\), checked in Section~\ref{cert}.
Put
\[
\begin{aligned}
 u&=(700,115,673,565,538,539,540,649,680,5,1,0),\\
 v&=(700,525,25,134,160,161,162,54,167,140,1,0).
\end{aligned}
\]
For both \((\lambda,w)=(210,u),(464,v)\), all twelve triples satisfy
\(w_Y=w_W+\lambda(w_X-w_W)\) in \(\F_q\). The two values of \(\lambda\)
are distinct, reciprocal and of order five. Thus \(s_{j,i}\mapsto
\lambda^j w_i\) defines a nonzero character, an eigenvector for
precomposition by the deck action induced by conjugation by \(m\).
The two characters are independent. Together they give a surjection
\(H(K)\to\F_q^2\), hence an isomorphism by the determinant.
We use them in the indicated order as the basis of characters.

\section{A single deleted column for all summands}
Let \(J=K^{\# n}\) for \(n>0\). Van Kampen's theorem applied to the
decomposing annuli identifies the exterior group with the free product
of \(n\) knot groups amalgamated along a common meridian. We can use
the designated \(m\) in each copy since oriented meridians are conjugate.
Rewriting with the same five representatives gives a single \(z\)
and \(55\) generators per copy. Each relation involves only one copy
and possibly \(z\). Killing \(z\) and abelianizing therefore gives
\[
 H(J)=H(K)^{\oplus n},\qquad
 \chi=((a_\nu,b_\nu))_{\nu=1}^n,\qquad a_\nu,b_\nu\in\F_q .
\]

This decomposition respects the linking forms. Indeed the lift of a
decomposing sphere is again a sphere, since it is cyclically branched
over two points. Capping either side by the branched cover of a ball
with a trivial arc gives the corresponding oriented summand. In the
exterior the annulus has a connected lift with core \(z\), so these
are the same inclusions on first homology as in the presentation.
Cycles and chains bounding multiples of them can be taken in their
own punctured summands. The gluing map between boundary spheres
reverses orientation. Both interiors retain their given orientations.
Thus distinct summands pair to zero and each retains its original form.
We repeat one oriented marking throughout. A change of lift acts by a deck isometry. In particular the
coordinate matrices of the forms on the copies are identical.

For a single pair \((a,b)\), set
\[
 p_{j,i}=\zeta^{\,a\,210^j u_i+b\,464^j v_i},\qquad
 \tau_j=\begin{cases}1& 0\le j<4,\\t&j=4.\end{cases}
\]
The exponent of \(\zeta\) is read modulo \(q\). The action sends
\(s_{j,i}\) to \(p_{j,i}\) and \(z\) to \(t\). Define \(P_{a,b}(t)\)
with the same indexing as the integer matrix, using the following row
for \eqref{rel}.
\begin{equation}\label{row}
 \mathbf e_{j,W}-\mathbf e_{j,Y}
 +\tau_j\bigl(p_{j,W}\mathbf e_{j+1,X}
               -p_{j,Y}\mathbf e_{j+1,W}\bigr).
\end{equation}
Write \(D_{a,b}=\det P_{a,b}\in\Z[\zeta][t]\).

\begin{lemma}\label{product}
If \(J\) is topologically slice, take \(M\) as in Section~2. For every
\(\chi\) killing \(M\) with all \(D_{a_\nu,b_\nu}\ne0\), we have
\begin{equation}\label{prod}
 \prod_{\nu=1}^n D_{a_\nu,b_\nu}
   =c\,t^k(t-1)^\ell h h^*,
 \quad c\in E^\times,\quad k,\ell\in\Z,\quad h\in\Lambda .
\end{equation}
\end{lemma}
\begin{proof}
The Fox complex of the presentation computes twisted first homology
with the chosen right action. Indeed the universal covers of the
presentation complex and the space are simply connected. Their
augmented free chain complexes are exact in degrees zero and one.
Extending them to resolutions without changing the maps through degree
two and tensoring with the right module gives the same first homology.

Work over \(R=\Lambda[(t-1)^{-1}]\). The first boundary has entry
\(t-1\) at \(z\), so projection away from \(z\) is an isomorphism
from its kernel to the free module on the other coordinates.
For the second boundary differentiate
\(s_{j,W}s_{j+1,X}=s_{j,Y}s_{j+1,W}\) by the prefix rule and subtract
the right side. On wrapping, the derivative of \(z s_{0,i}z^{-1}\)
after projection contributes \(t\mathbf e_{0,i}\). This gives exactly
\eqref{row}, including the convention that \(\mathbf e_{j,11}=0\).
The projected rows form the block diagonal sum of the \(P_{a_\nu,b_\nu}\).

Localization is flat. The nonzero determinant gives a torsion module
over \(R\), hence also torsion before localization since the fraction
field is unchanged. Localizing a diagonal presentation over the PID
\(\Lambda\) shows that the product of these determinants agrees
with \(\Delta_{J,\chi}\) up to a unit of \(R\). The units of \(R\)
are exactly \(c t^k(t-1)^\ell\) by unique factorization. Apply \eqref{norm}.
\end{proof}

\section{Two tests for a norm}
Let \(r=2803=4q-1\). This prime is \(3\bmod 4\). In
\(\kappa=\F_r[\iota]\), where \(\iota^2=-1\), take
\[
 \omega=488+726\iota,\qquad
 t_0=1947+2530\iota,\qquad t_1=97+1339\iota .
\]
Direct powering gives \(\omega^q=1\), \(\omega\ne1\), and
\(t_i^{r+1}=1\), \(t_i\ne1\), for \(i=0,1\).
A tilde denotes reduction via \(\Z[\zeta]\to\kappa\),
\(\zeta\mapsto\omega\). Since \(\omega^r=\omega^{-1}\), the reduction
of conjugation is Frobenius.

\begin{lemma}\label{even}
If \(D\in\Z[\zeta][t]\) has the form on the right of \eqref{prod}
and \(\widetilde D\ne0\), the multiplicity of each of \(t_0,t_1\)
in \(\widetilde D\) is even.
\end{lemma}
\begin{proof}
The kernel of reduction is a conjugation-stable nonzero prime of the
ring of integers \(\Z[\zeta]\). Localize there to obtain a discrete
valuation ring. Divide \(h\) by a coefficient of minimal valuation,
absorbing the scalar and its conjugate into \(c\). Now \(h,h^*\)
both have integral coefficients locally and nonzero reductions.
The minimum coefficient valuation is additive on products of Laurent
polynomials, as is seen by multiplying their primitive reductions.
Clearing any negative power of \(t-1\), and using
\(\widetilde D\ne0\), shows that the adjusted \(c\) has valuation zero.
Thus the equality reduces in \(\kappa(t)\).

For \(\alpha=t_0,t_1\), the reduced involution sends \(t-\alpha\)
to \(t^{-1}-\alpha^r=-\alpha^r t^{-1}(t-\alpha)\).
It preserves the order at \(\alpha\), while \(t\) and \(t-1\)
are units there. The two norm factors contribute equal multiplicities.
\end{proof}

\begin{proposition}[Finite certificate]\label{table}
The entries in the last column are nonzero at the indicated point for
every \(d\in\F_q^\times\). The middle column gives simple zeros.
\[
\begin{array}{ccl}
\toprule
\text{Point}&\text{Simple zero}&\text{Nonzero values}\\
\midrule
t_0&\tD_{0,0}&\tD_{d,0},\ \tD_{0,d}\\
t_1&\tD_{1,3}&\tD_{d,-3/d},\ \tD_{0,0}\\
\bottomrule
\end{array}
\]
\end{proposition}
The exact finite computation proving this proposition is given in
Section~\ref{cert}. In particular each determinant used in either row
is a nonzero polynomial after reduction, and hence also in characteristic
zero. The simple roots are only asserted in the residue field.

\section{Excluding all positive multiples}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose \(J=K^{\# n}\) is topologically slice for some \(n>0\).
Fix \(M\) as in Section~2, and let \(L\) be its annihilator in
\(\operatorname{Hom}(H(J),\F_q)\).

\paragraph{Two orthogonal codes.}
Identify the \(q\)-torsion in \(\Q/\Z\) with \(\F_q\) by sending
\(a/q\) to \(a\bmod q\). The nonsingular symmetric linking form
identifies \(H(J)\) with its dual, takes \(M\) to \(L\), and transports
the form to the dual. Thus \(L=L^\perp\) for the transported form and
\(\dim L=n\). Precomposition by the deck transformation corresponds
under this identification to the inverse deck transformation. It is
an isometry preserving \(L\).

Since the projections to the two eigenspaces are polynomials in the
action, \(L\) splits as their intersections with \(L\). Each eigenspace
is isotropic because neither eigenvalue squares to one. In a single
copy the cross pairing is therefore a nonzero scalar. By the marked
orthogonal decomposition above it is the same scalar in every copy.
It follows that there are subspaces \(A,B\leq\F_q^n\) with
\begin{equation}\label{codes}
 L=\{((x_\nu,y_\nu))_{\nu=1}^n:x\in A,\ y\in B\},
 \qquad B=A^\perp
\end{equation}
where the last perpendicular is for the standard dot product.
Indeed \(B\subseteq A^\perp\) and their dimensions agree.

\paragraph{The first point forces pairs.}
Use \((x,0)\) for \(x\in A\) in Lemma~\ref{product}.
By Proposition~\ref{table} the multiplicity at \(t_0\) of the reduced
product is exactly the number of zero coordinates of \(x\).
This number is even by Lemma~\ref{even}. Taking \(x=0\) already
forces \(n\) even. Thus every word in \(A\) has even weight, and
the same argument with \((0,y)\) gives the same property for \(B\).

For either code \(C=A,B\), the support of every subspace \(U\le C\)
has even size. Indeed, if \(\dim U=s>0\), sum the weights of one
representative of each line in \(U\). Each coordinate in the support
contributes \((q^s-q^{s-1})/(q-1)=q^{s-1}\) times, an odd number.
The zero subspace has empty support.

For a nonzero coordinate functional \(f\) on \(C\), the set
\(\supp C\setminus\supp(\ker f)\) consists of exactly the coordinates
that are nonzero multiples of \(f\). It has even size. Hence every
proportionality class of nonzero columns of a generator matrix contains
at least two columns. There are at least \(\dim C\) such classes by
rank, so \(2\dim C\le n\). As \(\dim A+\dim B=n\), equality holds
for both codes. In particular \(A\) has no zero column, each class
has exactly two columns, and representatives of the classes are
linearly independent.

\paragraph{The second point excludes a pair.}
Reorder the coordinates to put one pair first. There is a
\(d\in\F_q^\times\) such that \(x_2=d x_1\) for all \(x\in A\).
Independence of the representative columns lets us choose
\[
 x=(1,d,0,\ldots,0)\in A,\qquad
 y=(3,-3/d,0,\ldots,0)\in B .
\]
The second membership follows because \(3x'_1-3x'_2/d=0\)
for every \(x'\in A\). By \eqref{codes} this character kills \(M\).
Its reduced product is
\[
 \tD_{1,3}\,\tD_{d,-3/d}\,\tD_{0,0}^{\,n-2}.
\]
It has multiplicity one at \(t_1\) by Proposition~\ref{table}, also
when \(n=2\). This contradicts Lemmas~\ref{product} and~\ref{even}.
The topological class has infinite order. The smooth class maps to
it under the forgetful homomorphism, so also has infinite order.
\end{proof}

\section{Exact verification}\label{cert}
\begin{proof}[Proof of Proposition~\ref{table}]
The accompanying program \texttt{certificates/verify.py} uses
integer arithmetic and the Python standard library. The input consists
of the diagram, the two character vectors, the eigenvalues, \(\omega\)
and the two evaluation points given above. It checks primality by
trial division, reconstructs the triples and verifies the eigenvector
relations. Euclidean row operations on the integer relation matrix,
tracking row exchanges, give the determinant stated in Section~3.

For a point \(\alpha\), put \(P=\widetilde P_{a,b}\) and form
\[
 \mathcal J(\alpha)=
 \begin{pmatrix}P(\alpha)&0\\P'(\alpha)&P(\alpha)\end{pmatrix}.
\]
Only the terms with \(\tau_4=t\) in \eqref{row} contribute to \(P'\).
Replace each \(x+y\iota\) by the block
\(\left(\begin{smallmatrix}x&-y\\y&x\end{smallmatrix}\right)\)
over \(\F_r\). This doubles the rank over \(\kappa\).
Ordinary elimination over \(\F_r\) gives
\[
\begin{array}{ccrr}
\toprule
(a,b)&\alpha&\rk_{\F_r} P(\alpha)&\rk_{\F_r}\mathcal J(\alpha)\\
\midrule
(0,0)&t_0&108&218\\
(1,3)&t_1&108&218\\
\bottomrule
\end{array}
\]
Indeed, over \(\kappa[\eta]/(\eta^2)\) the matrix \(P(\alpha+\eta)\)
has 54 unit pivots by the first rank. Invertible operations reduce
it to \(54\) ones and one entry \(\beta\eta\) on the diagonal.
Its rank as a \(\kappa\)-linear map is \(109\) by the second rank,
so \(\beta\ne0\). Its determinant has zero constant term and nonzero
linear term in \(\eta\), proving simplicity.

For each integer \(d=1,\ldots,700\), the program checks rank \(110\)
for the three triples
\((d,0,t_0),(0,d,t_0),(d,-3/d,t_1)\), taking the inverse modulo \(q\).
It also checks rank \(110\) for \((0,0,t_1)\). The resulting counts
are \(1400/1400\), \(700/700\) and \(1/1\). These loops exhaust the
last column of Proposition~\ref{table}.
\end{proof}

\paragraph{Scope of the formalization.}
The accompanying Lean~4 project proves a conditional version of
Theorem~\ref{main}. In \texttt{Paper.infinite\_order}, the geometric
realization of the diagram, the marked geometric data, the Wirtinger
and connected-sum facts, the slice obstruction and the basic concordance
laws are inputs. This includes interpreting the filling and linking
form and identifying the space invariant in the slice theorem with
the order of twisted group homology. Starting with that group homology,
\texttt{Paper.bar\_to\_fox} compares the localized order to the deleted
determinant. The formalization also verifies the cyclic presentation,
the transport of the pairing and the obstruction for all \(n>0\).
One use of \texttt{native\_decide} for the finite tests adds a compiler
trust dependency. A second statement, \texttt{Paper.infinite\_order\_if\_checked},
takes those tests as an explicit hypothesis. Neither statement supplies
an end-to-end construction of the geometric inputs.

\paragraph{Contribution and use of AI.}
Zhonghan Wang designed the problem search, directed the investigation,
reviewed and revised the manuscript, and checked the argument and its
finite-field witnesses. The author takes responsibility for the results.
OpenAI Codex assisted with the literature search, proof development and
finite-field witness search, wrote and ran the verification code,
produced the Lean~4 formalization and drafted the manuscript.
The computational checks certify the specified
calculations. They do not constitute independent human review of the
proof or its use of the topological results.

\end{document}